\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\rep}{\operatorname{rep}}

\title{Synchronizing Spiking Networks with Fixed Edge Latencies\\ Takes $\Theta(n+L)$ Neurons}
\hypersetup{pdftitle={Synchronizing Spiking Networks with Fixed Edge Latencies Takes Theta(n+L) Neurons},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In an asynchronous spiking network every edge has its own latency, fixed over time, unknown to the designer and at most $L$. A synchronizer turns a network that works when all latencies are $1$ into one that works for all latencies. For networks of $n$ threshold gates, a synchronizer with $O(n+L\log L)$ neurons was known, together with a lower bound of $\Omega(\log L)$, and closing this gap was stated as an open problem. Our results are:
\begin{itemize}[leftmargin=1.5em]
\item If $L>n$, a network of $n$ threshold gates cannot guarantee a waiting time of more than $n$ rounds: for some latencies its output fires within $n$ rounds, or it never fires for any latencies.
\item Every network that computes NOT, and so every synchronizer, needs at least $L$ gates.
\item There is a synchronizer with at most $4n+16L+2$ neurons and at most $16L^2$ rounds for each simulated round. The previous bound on the time was $O(L^3)$.
\item The smallest timer with delay between $t$ and $O(Lt)$ has $\Theta(\min(t,L)+\log t)$ gates.
\end{itemize}
The theorems and corollaries of this paper are machine-checked in Lean~4 with Mathlib.
\end{abstract}

\section{Introduction}

Theoretical work on spiking neural networks mostly assumes that a spike needs one round to cross any synapse. In biological networks and in hardware the delays differ from synapse to synapse. A simple model for this was introduced in~\cite{HP}: every edge has a latency between $1$ and $L$ that does not change over time, but the network has to work for every choice of the latencies. A neuron keeps no record of earlier rounds, apart from what it sends to itself. So it cannot store an early spike until a late one arrives, and extra neurons have to provide the waiting time.

The construction of~\cite{HP} simulates a synchronous network of $n$ neurons with $O(n+L\log L)$ neurons. The term $L\log L$ comes from modules that do not depend on the network, in the first place a timer in which each of $O(\log L)$ counter bits is separated from the next by a chain of $L$ gates. In the other direction, a counting argument in~\cite{HP} shows that $\Omega(\log L)$ neurons are needed, already for a single NOT gate. Closing the gap was left open. If the latencies may change in every round, $\Omega(L)$ neurons are necessary~\cite{HPP}; for fixed latencies that work refers to the bound $\Omega(\log L)$.

We show that $\Theta(n+L)$ is the right answer for fixed latencies: a synchronizer with $4n+16L+2$ neurons exists for every network, and already the network with a single NOT gate needs $L$ gates. Table~\ref{tab} lists the bounds, which are new to our knowledge.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.27\textwidth}p{0.29\textwidth}p{0.34\textwidth}@{}}
\toprule
Quantity & Previous best bound & This paper\\
\midrule
Neurons for NOT, and for every synchronizer & $\Omega(\log L)$~\cite{HP} & at least $L$ (Corollaries~\ref{cor:not} and~\ref{cor:every})\\
Synchronizer, neurons & $O(n+L\log L)$~\cite{HP} & $4n+16L+2$ (Theorem~\ref{thm:sync})\\
Synchronizer, rounds per round & $O(L^3)$~\cite{HP} & $16L^2$ (Theorem~\ref{thm:sync})\\
Timer with delay in $[t,O(Lt)]$ & $O(L\log t)$~\cite{HP} & $\Theta(\min(t,L)+\log t)$ (Corollary~\ref{cor:timer})\\
\bottomrule
\end{tabular}
\caption{Bounds for latencies that are fixed over time and lie in $\{1,\dots,L\}$.}\label{tab}
\end{table}

\paragraph{Idea of the lower bound.} If all latencies are $1$, a network with $O(\log t)$ gates can wait for $t$ rounds by counting. Counting relies on the order in which spikes arrive, and the latencies control this order. We choose them so that at each gate the first spikes of all its excitatory neighbours arrive in the same round, while each inhibitory neighbour is still seen in a round before its first spike. A gate that can fire at all then fires as early as possible, and one new layer of gates fires in every round.

\paragraph{Idea of the synchronizer.} Waiting for $L$ rounds costs $L$ gates, but one supply of waiting time is enough for the whole network. A single spike travels around a ring of $16L$ gates. It passes four taps, at least $4L$ rounds apart, and these trigger four operations in every simulated neuron: compute, clear the old value, copy the new value, clear the store.

\section{Model}\label{sec:model}

We use the asynchronous model of~\cite{HP}. A network has threshold gates with real weights $w(u,v)$ and thresholds $b(v)\ge 0$. Every neuron is excitatory (all outgoing weights are $\ge 0$) or inhibitory (all are $\le 0$). Each edge $(u,v)$ has a latency $\ell(u,v)\in\{1,\dots,L\}$, fixed over time. Self-loops have latency $1$; without this assumption even an AND gate is impossible~\cite{HPP}. Gate $v$ fires in round $\tau\ge 1$ if and only if
\[
\sum_{u}w(u,v)\,\bigl[u\text{ fires in round }\tau-\ell(u,v)\bigr]\;\ge\; b(v).
\]
No neuron fires before round $0$. The neurons that fire in round $0$ are given and are called \emph{start neurons}. The designer knows $L$ but not the latencies, and a network is correct for a task if it is correct for every choice of the latencies.

Networks with random gates are covered in the sense of~\cite{HP}: the random bits of every simulated neuron are fixed first. The lower bound is for threshold gates.

\section{The lower bound}

\begin{theorem}\label{thm:lower}
Take a network with a set $S$ of start neurons, and $n$ further gates, one of which is the output gate $y$. Either $y$ never fires, whatever the latencies are, or there are latencies in $\{1,\dots,n+1\}$ for which $y$ fires in one of the rounds $1,\dots,n$.
\end{theorem}

\begin{proof}
Write $w^+=\max(w,0)$. Let $F_0=S$, and let $F_{k+1}$ consist of $F_k$ and all gates $v$ with
\[
\sum_{u\in F_k}w^+(u,v)\ge b(v).
\]
Let $F$ be the union of all $F_k$, and for $v\in F$ let $f(v)$ be the smallest $k$ with $v\in F_k$. If $F_{k+1}=F_k$, then all later layers are the same. So the layers grow strictly until they stop, and $f(v)\le n$ for all $v\in F$.

\emph{Case $y\notin F$.} For every $v\notin F$ we have $\sum_{u\in F}w^+(u,v)<b(v)$. Then no gate outside $F$ ever fires, for any latencies: in the first round in which one of them would fire, its potential comes only from neurons in $F$ and is at most $\sum_{u\in F}w^+(u,v)<b(v)$.

\emph{Case $y\in F$.} For $u\ne v$ choose
\[
\ell(u,v)=\begin{cases}
f(v)-f(u) & \text{if }u,v\in F,\ f(u)<f(v),\ w(u,v)\ge 0,\\
f(v)-f(u)+1 & \text{if }u,v\in F,\ f(u)<f(v),\ w(u,v)<0,\\
n+1 & \text{otherwise.}
\end{cases}
\]
These latencies lie in $\{1,\dots,n+1\}$. We show by induction on $\tau\le n$ that a neuron $v\in F$ is silent in round $\tau$ if $\tau<f(v)$ and fires if $\tau=f(v)$, and that a gate $v\notin F$ is silent in round $\tau$. For $\tau=0$ this is the choice of the start neurons. Let $1\le\tau\le n$. Edges of latency $n+1$ have delivered nothing up to round $\tau$.
\begin{itemize}
\item Let $v\in F$ and $\tau<f(v)$. An edge with $f(u)<f(v)$ shows $v$ the state of $u$ in round $\tau-f(v)+f(u)<f(u)$ or in an earlier round, and $u$ was silent then. The self-loop shows round $\tau-1<f(v)$, when $v$ was silent. So the potential of $v$ is $0$. Since $f(v)\ge 2$, the gate $v$ is not in $F_1$, so $b(v)>0$, and $v$ is silent.
\item Let $v\in F$ and $\tau=f(v)$. An edge with $f(u)<f(v)$ and $w(u,v)\ge0$ shows the state of $u$ in round $f(u)$, when $u$ fires. An edge with $w(u,v)<0$ shows round $f(u)-1$, when $u$ was silent. The self-loop shows round $f(v)-1$, when $v$ was silent. So the potential of $v$ is the sum of $w^+(u,v)$ over $F_{f(v)-1}$. This is at least $b(v)$, and $v$ fires.
\item Let $v\notin F$. All edges into $v$ except the self-loop have latency $n+1$, and $v$ was silent before, so its potential is $0$. Since $v\notin F_1$, we have $b(v)>0$, and $v$ is silent.
\end{itemize}
So $y$ fires in round $f(y)$, and $1\le f(y)\le n$.
\end{proof}

A chain of $n$ gates fires after at least $n$ rounds for all latencies, so the bound $n$ is attained.

\begin{corollary}\label{cor:not}
Let a network have an input $x$, which either fires in every round or never fires, a set of start neurons, and $n$ further gates with an output $y$ among them. Suppose that for all latencies in $\{1,\dots,L\}$ the output fires in at least one round $\ge1$ if $x$ is silent, and in no round $\ge 1$ if $x$ fires. Then $n\ge L$.
\end{corollary}

\begin{proof}
Suppose that $n+1\le L$, and apply Theorem~\ref{thm:lower} to the network with $x$ silent. Since $y$ fires, there are latencies for which $y$ fires in some round $r\le n$. Give all edges that leave $x$ latency $n+1$. This changes nothing while $x$ is silent. If $x$ fires, its first spike arrives in round $n+1$. So all gates behave in rounds $0,\dots,n$ as if $x$ were silent, and $y$ fires in round $r$, a contradiction.
\end{proof}

The proof only uses that no spike of $x$ arrives before round $n+1$. So it also covers an input that fires in some rounds of each phase only.

Corollary~\ref{cor:every} applies this to synchronizers.

\section{The synchronizer}

\begin{theorem}\label{thm:sync}
For every synchronous network $N$ with $n$ neurons and every $L$ there is a network $N'$ with at most $4n+16L+2$ neurons that contains the neurons of $N$, such that for all latencies in $\{1,\dots,L\}$ the execution of $N'$ splits into phases $0,1,2,\dots$, each at most $16L^2$ rounds long, and a neuron $v$ of $N$ fires in phase $p$ of $N'$ if and only if it fires in round $p$ of $N$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>={Stealth[length=2mm]},
 g/.style={circle,draw,minimum size=8mm,inner sep=1pt},
 inh/.style={g,fill=black!12},
 tapn/.style={g,line width=1pt},
 neg/.style={-{Circle[length=1.6mm]},densely dashed}]
\node[tapn] (P0) at (0,0) {$P_0$};
\node[tapn] (P1) at (3.6,0) {$P_1$};
\node[tapn] (P2) at (7.2,0) {$P_2$};
\node[tapn] (P3) at (10.8,0) {$P_3$};
\foreach \a/\b in {P0/P1,P1/P2,P2/P3} \draw[->] (\a) -- node[above]{$4L$ gates} (\b);
\draw[->] (P3) to[out=145,in=35,looseness=0.55] node[above]{$4L$ gates} (P0);
\node[g] (v) at (0,-3.4) {$v$};
\node[g] (m) at (5.4,-3.4) {$m_v$};
\node[g] (s) at (9,-3.4) {$s_v$};
\node[inh] (RA) at (3.6,-1.7) {$R_A$};
\node[inh] (RC) at (10.8,-1.7) {$R_C$};
\node (in) at (-2.6,-3.4) {$\rep(u)$};
\node (out) at (11.8,-3.4) {$\rep(v)$};
\draw[->] (in) -- node[above]{$w(u,v)$} (v);
\draw[->] (P0) -- node[left]{$W(v)$} (v);
\draw[->] (v) -- node[below,pos=0.35]{$1$} (m);
\draw[->] (m) -- node[below]{$1$} (s);
\draw[->] (P1) -- node[left]{$1$} (RA);
\draw[->] (P3) -- node[right]{$1$} (RC);
\draw[->] (P2) -- node[left,pos=0.25]{$1$} (s);
\draw[neg] (RA) to[out=-60,in=-125,looseness=1.35] node[below=3pt,pos=0.6]{$-4$} (s);
\draw[neg] (RC) to[out=195,in=50] node[above,pos=0.72]{$-2$} (m);
\draw[->] (s) -- (out);
\draw[->] (m) to[out=135,in=100,looseness=6] node[above]{$1$} (m);
\draw[->] (s) to[out=325,in=290,looseness=6] node[right]{$2$} (s);
\end{tikzpicture}
\caption{The ring with its four taps, and the gates for one neuron $v$ of the simulated network. Dashed edges are inhibitory. The spike on the ring makes $v$ compute ($P_0$), clears the old value in $s_v$ ($P_1$), copies the new value from $m_v$ to $s_v$ ($P_2$), and clears $m_v$ ($P_3$).}\label{fig}
\end{figure}

\paragraph{Construction (Figure~\ref{fig}).}
\begin{itemize}
\item \emph{Ring.} There are $16L$ gates $c_0,\dots,c_{16L-1}$ with threshold $1$ and edges $c_i\to c_{i+1}$ (cyclic) of weight $1$. The gates $P_j=c_{4Lj}$ for $j=0,1,2,3$ are the taps.
\item \emph{Two inhibitors.} $R_A$ has threshold $1$ and input $P_1$, and $R_C$ has threshold $1$ and input $P_3$, each with weight $1$.
\item \emph{Gates for each neuron $v$ of $N$}, with threshold $b(v)$ and $W(v)=1+\sum_u|w(u,v)|$:
 \begin{itemize}
 \item the gate $v$ itself, with threshold $b(v)+W(v)$, an edge of weight $W(v)$ from $P_0$, and an edge of weight $w(u,v)$ from the representative $\rep(u)$ of each in-neighbour $u$ in $N$;
 \item a gate $m_v$ with threshold $1$, a self-loop of weight $1$, and edges of weight $1$ from $v$ and $-2$ from $R_C$;
 \item a gate $s_v$ with threshold $2$, a self-loop of weight $2$, and edges of weight $1$ from $m_v$, $1$ from $P_2$ and $-4$ from $R_A$;
 \item if $v$ is inhibitory in $N$, an inhibitory gate $s'_v$ with threshold $1$ and an edge of weight $1$ from $s_v$.
 \end{itemize}
 Here $\rep(u)=s_u$ if $u$ is excitatory, and $\rep(u)=s'_u$ if $u$ is inhibitory. So $s'_u$ carries the sign of an inhibitory neuron $u$, and $u$ itself is excitatory in $N'$.
\item \emph{Start.} In round $0$ the gate $c_1$ fires, and so do the neurons $v$ that fire in round $0$ of $N$.
\end{itemize}
An input neuron $v$ of $N$ has the gates $m_v$, $s_v$ and $s'_v$, but $v$ itself has no gate rule. If its value in round $p$ is on, it fires in one or more of the first $L+1$ rounds of phase $p$. It may also fire later in the phase if its value in round $p+1$ is on as well. If its value in round $p$ is off, it is silent in the whole phase $p$. So an input that is constantly on may fire in every round.

\begin{proof}[Proof of Theorem~\ref{thm:sync}]
The spike on the ring moves forward by one gate in at least $1$ and at most $L$ rounds. So it needs at least $4L$ and at most $4L^2$ rounds from one tap to the next, and at least $4L-1$ rounds from the start to $P_1$. Phase $p\ge1$ begins in the round in which $P_0$ fires for the $p$-th time, and phase $0$ begins in round $0$. A phase lasts at most $16L^2$ rounds.

Inputs that fire later than in the first $L+1$ rounds of a phase are treated at the end. For all other neurons $v$ we show by induction on $p$:
\begin{enumerate}[(i)]
\item the neuron $v$ fires in phase $p$ if and only if it fires in round $p$ of $N$, and only in the first $L+1$ rounds of the phase;
\item at the start of phase $p\ge 1$ all $m_v$ are silent and are seen as silent by $s_v$. For at least $L$ rounds all gates have seen $\rep(v)$ constantly as firing if $v$ fired in round $p-1$ of $N$, and constantly as silent otherwise. This stays so until $P_1$ fires in phase $p$.
\end{enumerate}
Phase $0$ satisfies (i) by the choice of the start and the convention for inputs, and at its start all gates $m_v$, $s_v$, $s'_v$ are silent. Let $p\ge0$ and let $T_0$ be the first round of phase $p$.

\emph{Compute} ($p\ge1$). Without the spike of $P_0$ the potential of $v$ is at most $W(v)-1<b(v)+W(v)$, so $v$ is silent. The spike of $P_0$ reaches $v$ in one of the rounds $T_0+1,\dots,T_0+L$. In this round the potential is $W(v)$ plus the potential of $v$ in round $p$ of $N$, by (ii). So (i) holds for $p$.

\emph{Store.} The spike of $v$ reaches $m_v$ by round $T_0+2L$, and $m_v$ then fires in every round until the spike of $R_C$ arrives, because of its self-loop. The gate $s_v$ sees this from round $T_0+3L$ at the latest. If $v$ does not fire, $m_v$ stays silent.

\emph{Clear the old value.} $P_1$ fires in a round $T_1\ge T_0+4L-1$. The spike of $R_A$ reaches $s_v$ by round $T_1+2L$, when the spike of $P_2$ has not been sent yet and the potential of $s_v$ is at most $2+1-4<2$. So $s_v$ becomes silent. It stays silent, because $m_v$ alone contributes $1<2$. All gates see $\rep(v)$ as silent from round $T_1+4L$ at the latest.

\emph{Copy.} $P_2$ fires in a round $T_2\ge T_1+4L$. Its spike reaches $s_v$ in one of the rounds $T_2+1,\dots,T_2+L$. The gate $s_v$ is silent then, and its potential is $1+1=2$ if $m_v$ fires and $1$ otherwise. So $s_v$ starts to fire if and only if $v$ fired in phase $p$, and its self-loop keeps it firing. All gates see the new value of $\rep(v)$ constantly from round $T_2+3L$ on.

\emph{Clear the store.} $P_3$ fires in a round $T_3\ge T_2+4L$, after the copy is complete. The spike of $R_C$ reaches $m_v$ by round $T_3+2L$. No spike of $v$ arrives in that round, so the potential of $m_v$ is at most $1-2<1$, so $m_v$ becomes silent, and $s_v$ sees this by round $T_3+3L$. The next phase begins in round $T_3+4L$ or later, and no gate $s_v$ changes before the next spike of $P_1$. This is (ii) for $p+1$.

The network has $16L$ ring gates, two inhibitors and at most four gates for each neuron of $N$.

Let $v$ be an input that also fires after the first $L+1$ rounds of phase $p$. Then its value is on in the rounds $p$ and $p+1$ of $N$. Its late spikes reach $m_v$ in phase $p$ or in the first $L$ rounds of phase $p+1$. Before the spike of $R_C$ they change nothing, since $m_v$ fires already. After it, $m_v$ may fire again and may still fire when phase $p+1$ begins. This does no harm: $m_v$ has to fire in phase $p+1$ anyway, and $s_v$ does not react to $m_v$ before the next spike of $P_2$.
\end{proof}

\paragraph{Every synchronizer needs $L$ gates.} Let $N'$ be a network that contains the neurons of $N$. We say that $N'$ \emph{simulates} $N$ for latencies up to $L$ if for all latencies in $\{1,\dots,L\}$ and all values of the inputs there are phases $0,1,2,\dots$, which begin in rounds $0=A_0<A_1<\cdots$, such that a neuron of $N$ fires in phase $p$ of $N'$ if and only if it fires in round $p$ of $N$, whenever the inputs follow the rule stated before the proof of Theorem~\ref{thm:sync}. The phases may have any length. A synchronizer gives, for every network $N$, a network that simulates $N$.

\begin{corollary}\label{cor:every}
Let $N$ consist of an input $x$ and one gate $z$ with threshold $0$ and weight $-1$ from $x$, without start neurons. Every network that simulates $N$ for latencies up to $L$ has at least $L$ gates, not counting its start neurons and $x$.
\end{corollary}

\begin{proof}
Let $x$ be silent. Then $z$ fires in every round $\ge1$ of $N$, so it fires in phase $1$ of $N'$, which begins in round $1$ or later. Now let $x$ be always on. It may then fire in every round of $N'$. Since $z$ never fires in $N$, it never fires in $N'$. Moreover, $z$ is not a start neuron of $N'$, since it does not fire in round $0$ of $N$. So $N'$ satisfies the assumption of Corollary~\ref{cor:not}.
\end{proof}

\section{Timers}

A \emph{timer} with parameter $t$ is a network with one start neuron whose output gate first fires in round $t$ or later, and in round $O(Lt)$ at the latest, for all latencies in $\{1,\dots,L\}$.

\begin{corollary}\label{cor:timer}
A timer with parameter $t\ge1$ has $n$ gates with $n\ge\min(t,L)$ and $t<2^{n+1}$. There is one with at most $17\min(t,L)+8\lceil\log_2t\rceil$ gates, whose output first fires in round $33Lt$ at the latest. So the smallest number of gates is $\Theta(\min(t,L)+\log t)$.
\end{corollary}

\begin{proof}
\emph{Lower bound.} Let the timer have $n$ gates. If $n+1\le L$, then Theorem~\ref{thm:lower} gives latencies for which the output fires in a round $\le n$, so $t\le n$. Hence $n\ge\min(t,L)$. If all latencies are $1$, the firing pattern of the $n$ gates and the start neuron in one round determines the pattern in the next. Since the output fires, the patterns up to its first spike are all different, so $t<2^{n+1}$.

\emph{Upper bound.} If $t\le L$, a chain of $t$ gates fires after at least $t$ and at most $Lt$ rounds. Let $t>L$, and let $k$ be the smallest number with $t\le L2^k$. Then $k\ge1$, $L2^{k-1}<t$ and $k\le\lceil\log_2t\rceil$. We first build a synchronous counter with $2k$ gates. For $0\le j<k$ there are an excitatory gate $p_j$ with threshold $2^j-1$ and an inhibitory gate $q_j$ with threshold $2^{j+1}-1$. For $i\le j$ there are edges of weight $2^i$ from $p_i$ to $p_j$ and $q_j$, and edges of weight $-2^i$ from $q_i$ to $p_j$ and $q_j$. No gate fires in round $0$. We claim that in every round $\tau$
\[
\sum_{i\le j}2^i\bigl([p_i\text{ fires}]-[q_i\text{ fires}]\bigr)=\tau\bmod 2^{j+1}\qquad(0\le j<k).
\]
This holds for $\tau=0$. If it holds for $\tau$ and $m=\tau\bmod2^{j+1}$, then in round $\tau+1$ the gate $p_j$ fires if and only if $m+1\ge2^j$, and $q_j$ fires if and only if $m+1=2^{j+1}$. So $[p_j\text{ fires}]-[q_j\text{ fires}]$ is $1$ if $2^j\le m+1<2^{j+1}$ and $0$ otherwise. This is the bit of $\tau+1$ with value $2^j$, and the claim holds for $\tau+1$. So $q_{k-1}$ fires for the first time in round $2^k$.

Apply Theorem~\ref{thm:sync} to the counter, with output $q_{k-1}$. The only start neuron is $c_1$, and there are $8k+16L+1\le17\min(t,L)+8\lceil\log_2t\rceil$ further gates. The output first fires in phase $2^k$, in one of its first $L+1$ rounds. Every phase has at least $16L-1$ rounds, so this is in round $(16L-1)2^k\ge t$ or later, and in round $16L^2\,2^k+L\le33Lt$ at the latest.
\end{proof}

\section{Scope and checks}\label{sec:scope}

The latencies are fixed over time. If they may change in every round, the lower bound still holds, since fixed latencies are a special case; for that model a bound of $\Omega(L)$ was shown in~\cite{HPP}. The synchronizer uses that a neuron which fires in every round is seen as firing in every round, and this needs fixed latencies. Theorem~\ref{thm:lower} is about threshold gates that are at rest before round $0$. The factor $16$ is not optimized.

Lean~4 with Mathlib machine-checks, with the standard axioms only, Theorem~\ref{thm:lower} (for arbitrary real weights), Corollary~\ref{cor:not}, Theorem~\ref{thm:sync} with input neurons, Corollary~\ref{cor:every}, and both bounds of Corollary~\ref{cor:timer} with the constants stated there. The remark on random gates in Section~\ref{sec:model} is not formalized. The files are in the folder \texttt{lean/NeuralSynchronizer} of~\cite{REPO}.

Scripts in the repository~\cite{REPO} run the latencies of Theorem~\ref{thm:lower} on random networks with up to $9$ gates and confirm the first firing round of every gate. They also run the network of Theorem~\ref{thm:sync} for random networks with up to $6$ neurons and $L\le5$, some of them inputs, with random and extreme latencies, and find the synchronous execution in all nine phases.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims, and is responsible for the content. The Lean files in the repository machine-check the statements listed in Section~\ref{sec:scope}.

\end{document}